\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[a4paper,margin=30mm]{geometry}
\usepackage{amssymb,mathtools}
\usepackage{newpxtext,newpxmath}
\usepackage{microtype,enumitem}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=green!35!black,
  urlcolor=blue!50!black,pdfauthor={Chieu-Minh Tran},
  pdftitle={Sparse characters and Bays's weak conjecture on intersections with tori in positive characteristic}]{hyperref}
\usepackage[capitalize,nameinlink]{cleveref}
\setlist{leftmargin=2.2em,topsep=3pt,itemsep=2pt}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem*{conjecture*}{Conjecture}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{notation}[theorem]{Notation}
\crefname{mainthm}{Theorem}{Theorems}

\newcommand{\G}{\mathbb G_{\mathrm m}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\N}{\mathbb N}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\UU}{\mathcal U}
\newcommand{\sZ}{{}^*\Z}
\newcommand{\sN}{{}^*\N}
\newcommand{\CIT}{\mathrm{CIT}_p}
\newcommand{\ACF}{\mathrm{ACF}}
\newcommand{\calR}{\mathcal R}
\newcommand{\Pbar}{\overline P}
\DeclareMathOperator{\dlog}{dlog}
\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\acl}{acl}
\DeclareMathOperator{\loc}{loc}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\spn}{span}
\newcommand{\td}[2]{\trdeg(#1/#2)}
\newcommand{\gen}[1]{\langle #1\rangle}
\newcommand{\cond}[2]{\rho(#1\mid #2)}
\newcommand{\infom}[2]{I(#1\,;\,#2)}

\begin{document}

\title[Sparse characters and Bays's weak \texorpdfstring{$\CIT$}{CITp}]%
{Sparse characters and Bays's weak conjecture on intersections with tori in positive characteristic}

\author{Chieu-Minh Tran}
\address{Department of Mathematics, National University of Singapore,
Block S17, 10 Lower Kent Ridge Road, Singapore 119076}
\email{trancm@nus.edu.sg}
\urladdr{https://orcid.org/0000-0003-0037-9009}

\date{2 January 2027}


\begin{abstract}
We prove Bays's weak conjecture on intersections with tori ($\CIT$) for
algebraic tori over algebraically closed fields of characteristic $p>0$.
In characteristic zero, Zilber's weak CIT provides, for each algebraic family
of subvarieties of $\G^n$, a finite list of nonzero characters that is constant
on every atypical intersection with a coset of a subtorus. In characteristic
$p$ such a list cannot exist, by an example of Bays and Zilber. We show that
the correct replacement is a finite list of \emph{sparse} characters: integer
vectors of the form $\sum_{\nu} p^{a_\nu}v_\nu$ with a bounded number of terms,
bounded vectors $v_\nu$ and arbitrary exponents $a_\nu\in\N$. More precisely,
every atypical component of excess $e$ lies in the level set of $e$
independent sparse characters of uniformly bounded complexity, and of $e+1$
such characters under a natural freeness condition. We also prove the
arithmetic form of the conjecture, for torsion translates and, more generally,
for translates by the division hull of a group of finite rank.

The proof passes through an ultraproduct inequality in the spirit of
Kowalski's positive characteristic Ax--Schanuel theorem. We filter the
multiplicative relations of an ultraproduct of function fields by
Frobenius depth, estimate each graded piece by a descent of logarithmic
differentials through the perfect core, and bound the contribution of the
levels created by cancellation by a boundary estimate for invariant
submodular functions on the value group of the shifts. Parts of the combinatorial and
linear-algebraic core of the argument have been formalised in Lean~4 with
Mathlib; the main theorems are not formalised end to end.
\end{abstract}

\maketitle
\setcounter{tocdepth}{1}
\tableofcontents
\section{Introduction}\label{sec:intro}

\subsection{Weak CIT and its failure in positive characteristic}
Throughout, $p$ is a prime and $K\models\ACF_p$. We work in the torus
$\G^n$ over $K$ and write $x^m=\prod_j x_j^{m_j}$ for $m\in\Z^n$. Let
$X\subseteq\G^n$ be a closed subvariety, $T\le\G^n$ a subtorus and
$c\in\G^n(K)$. An irreducible component $S$ of $X\cap cT$ is
\emph{atypical} if
\[
  \epsilon(S,X,T)\coloneqq\dim S-\bigl(\dim X+\dim T-n\bigr)>0 .
\]
The conjecture on intersections with tori (CIT) was formulated by Zilber
\cite{Zilber02} in the course of his work on pseudo-exponentiation. It
belongs to the circle of problems on unlikely intersections studied by
Bombieri, Masser and Zannier \cite{BMZ99,BMZ07,BMZ08}, Maurin \cite{Maurin08},
Pink \cite{Pink05} and many others; see Zannier's monograph \cite{Zannier12}
and Habegger--Pila \cite{HabeggerPila16}. Its \emph{weak} form, which Zilber
deduced from Ax's differential Schanuel theorem \cite{Ax71,Ax72}, states
the following in characteristic zero \cite[Corollary~3]{Zilber02}: for a
parametric family of subvarieties $X$ there is a finite set of nonzero
characters such that every atypical component $S$ of $X\cap cT$ lies in a
level set of one of them. Kirby extended this to semiabelian varieties,
with the bound on the codimension of the subgroup given by the atypicality
\cite[Theorem~4.6]{Kirby09}; see also Kirby--Zilber \cite{KirbyZilber14}.

In characteristic $p$ the situation is very different: Bays and Zilber
observed that weak CIT fails \cite[Bemerkung~2.4]{BHMW09}; see also
\cite[\S1.3]{Kow26}. Zilber proposed a conjectural substitute in positive
characteristic at the end of his survey \cite{Zilber05}; see also
\cite{Kow24}. We recall the example of Bays and Zilber.

\begin{example}[Bays--Zilber]\label{ex:BZ}
Let $C=\{u+v=1\}\subseteq\G^2$, put $X=C\times C\subseteq\G^4$, and let
$T_q\le\G^4$ be the graph of the $q$-power map on $\G^2$, where $q=p^a$.
The expected dimension of $X\cap T_q$ is $2+2-4=0$. Since
$(1-t)^q=1-t^q$, the intersection contains the curve
\[
   S_q=\{(t,1-t,t^q,(1-t)^q):t\ne0,1\}.
\]
Comparing orders at $t=0$ and $t=1$ shows that $x^m$ is constant on $S_q$
if and only if $m_1+qm_3=m_2+qm_4=0$. Every nonzero such $m$ has
$\|m\|_\infty\ge q$, so no finite list of characters works uniformly in $q$.
On the other hand, the two vectors
\[
    (-q,0,1,0),\qquad (0,-q,0,1)
\]
span this lattice for every $q$, and both are given by a single
\emph{polynomial} vector evaluated at the power $q$ of $p$.
\end{example}

\subsection{Bays's conjecture}
Motivated by this example, Bays formulated in an unpublished manuscript
\cite{Bays07} a positive characteristic version of CIT, and a weak version in
which the finite list of characters is replaced by finitely many polynomial
vectors evaluated at powers of $p$. We follow the account in
\cite[\S6.4]{Kow26}, which cites \cite[Definition~2.1 and Conjecture~5.2]{Bays07}.

\begin{conjecture*}[Bays's weak $\CIT$]
Let $K\models\ACF_p$ and let $W\subseteq\G^n$ be a subvariety defined over $K$.
There are finitely many polynomial vectors
$F_j\in\Z[X_1,\dots,X_{s_j}]^n$, $j=1,\dots,l$, with the following property.
If $T\le\G^n$ is a subtorus, $c\in\G^n(K)$ and $S$ is an atypical component of
$W\cap cT$, then for some $j$ and some $t_1,\dots,t_{s_j}\in\N$ the vector
$m=F_j(p^{t_1},\dots,p^{t_{s_j}})$ is nonzero and $x^m$ is constant on $S$.
\end{conjecture*}

In the arithmetic version \cite[Conjecture~5.3]{Bays07} the point $c$ is
torsion and the conclusion is strengthened to $x^m=1$ on $S$. According to
\cite[\S6.4]{Kow26}, Bays observes that this version is equivalent to his
formulation of $\CIT$ \cite[Conjecture~2.1]{Bays07}. Kowalski announces that
the weak and the arithmetic versions are equivalent, in all ambient
dimensions taken together, to an ultraproduct statement
\cite[Proposition~6.12 and (6.1)]{Kow26}, and that the arithmetic version
holds for $n\le 3$. His work builds on his positive characteristic
Ax--Schanuel theorems \cite{Kow12,Kow19,Kow24}. We have not been able to
consult \cite{Bays07} directly, and we rely on \cite[\S6.4]{Kow26} for its
statements.

\subsection{Main results}
We say that $m\in\Z^n$ has \emph{Frobenius complexity at most $B$} if
\begin{equation}\label{eq:sparse}
  m=\sum_{\nu=1}^{B}p^{a_\nu}v_\nu,\qquad
  a_\nu\in\N,\quad v_\nu\in\Z^n,\quad \|v_\nu\|_\infty\le B .
\end{equation}
Here $\N=\{0,1,2,\dots\}$, zero terms are allowed and the exponents are
unrestricted. Vectors of uniformly bounded complexity are called
\emph{sparse}. A bound on the complexity is the same as a finite list of
polynomial vectors evaluated at powers of $p$ (\cref{lem:sparse-poly}), so
sparse characters are exactly the characters allowed in Bays's conjecture.

For an irreducible subvariety $S\subseteq X$ put
\[
 \Lambda(S)=\{m\in\Z^n:x^m|_S\in K^\times\},\qquad
 t(S)=\rk_{\Z}\Lambda(S),\qquad
 e(S,X)=\dim S+t(S)-\dim X .
\]
We call $S$ \emph{free} if $t(S)=0$. Independence of integer vectors always
means linear independence over $\Q$.

\begin{mainthm}[Uniform geometric bound]\label{thm:geo}
Fix $p$, $n$ and bounds on the number and the degrees of the polynomial
equations defining $X\subseteq\G^n$. There is $B\in\N$, independent of the
coefficients of the equations and of $K$, with the following property.
For every irreducible closed $S\subseteq X$ with $e=e(S,X)>0$, the lattice
$\Lambda(S)$ contains $e$ independent vectors of Frobenius complexity at
most $B$. If $X$ is irreducible and $e>t(X)$, it contains $e+1$ such vectors.
\end{mainthm}

\begin{corollary}[Bays's weak $\CIT$]\label{cor:weak}
Bays's weak $\CIT$ holds. More precisely, for $X$ in a fixed algebraic
family, every atypical component $S$ of $X\cap cT$ lies in the level sets of
$\epsilon(S,X,T)$ independent characters, each taken from a fixed finite list
of polynomial vectors evaluated at powers of $p$.
\end{corollary}

\begin{proof}
The characters trivial on $T$ form a lattice of rank $n-\dim T$ contained in
$\Lambda(S)$, so $e(S,X)\ge\epsilon(S,X,T)$. A family of finite type admits,
after passing to a finite affine cover and clearing denominators of Laurent
polynomials, a uniform bound on the number and degrees of defining equations.
Apply \cref{thm:geo} and \cref{lem:sparse-poly}.
\end{proof}

The characters produced need not be trivial on $T$; they concern $S$ itself.
If $S$ is a prime divisor on a free irreducible $X$, then $e(S,X)=t(S)-1$,
and if $t(S)\ge2$ the second assertion of \cref{thm:geo} provides a basis of
$\Q\otimes\Lambda(S)$ by sparse vectors. The curves $S_q$ of
\cref{ex:BZ} show that this is sharp: $C\times C$ is free, and
$e(S_q,X)=1+2-2=1$ while $\Lambda(S_q)$ has rank $2$.

For the arithmetic statement let $C_0=\overline{\Fp}\subseteq K$, and let
$g=(g_1,\dots,g_s)\in(K^\times)^s$ be multiplicatively independent modulo
$C_0^\times$. Put
\[
 \Delta_g=\{a\in K^\times: a^N\in C_0^\times\gen{g_1,\ldots,g_s}
 \text{ for some integer }N\ge1\},
\]
and for irreducible $S$ let $t_g(S)=\rk_{\Z}\{m:x^m|_S\in\Delta_g\}$. For
$g$ empty, $\Delta_g=C_0^\times$ is the torsion subgroup of $K^\times$.

\begin{mainthm}[Arithmetic bound]\label{thm:arith}
Fix $X$ and $g$. There is $B$ such that for every irreducible closed
$S\subseteq X$ with $e_g=\dim S+t_g(S)-\dim X>0$ there are $e_g$ equations
\[
   x^{m_j}g^{\beta_j}=1\quad\text{on }S,\qquad j=1,\dots,e_g,
\]
with $m_1,\dots,m_{e_g}$ independent and all concatenated vectors
$(m_j,\beta_j)\in\Z^{n+s}$ of Frobenius complexity at most $B$. In
particular, if $c$ is torsion, every atypical component $S$ of $X\cap cT$
satisfies $x^m=1$ for some nonzero $m$ of complexity bounded in terms of
$X$ and $p$ only.
\end{mainthm}

Unlike \cref{thm:geo}, the bound in \cref{thm:arith} cannot be made uniform
in families (\cref{ex:nonuniform}).

Both theorems follow from an inequality for ultraproducts of function
fields (\cref{thm:ultra}), which for $\ell=0$ is the implication
\cite[(6.1)]{Kow26}. In the language of \cref{sec:ultra}: if $x$ is an
$n$-tuple in an ultraproduct of function fields over algebraically closed
fields $k_i$, with almost-everywhere transcendence degree $d$ and rank $R$
modulo constants, and if $\ell$ is the rank of the sparse relations of $x$
over $k=\prod_\UU k_i$, then
\[
   \td{x}{k(\sigma_a x:a\in\sZ,\ a>\Z)}\ \ge\ d+n-R-\ell ,
\]
where $\sigma_a$ is the nonstandard Frobenius power. The left-hand side is
the transcendence degree that $x$ contributes when all of its infinitely
later Frobenius shifts are already known.

\subsection{Strategy of the proof}
The difficulty is a change of constants. In an ultraproduct of function
fields a nonconstant function may have $p^j$-th roots for every standard
$j$; it lies in the perfect core $P=\bigcap_jL^{p^j}$. A differential
argument sees such a function as a constant. This is the phenomenon
discussed at the end of \cite[\S6.4]{Kow26}, where it is stated that it is
not known how to pass from a drop in rank over $P$ to a relation over $k$
with exponents in $\calR=\Z[p^a:a\in\sN]$.

We record for each multiplicative direction the Frobenius level at which it
first becomes visible. This gives a filtration by \emph{depth}, indexed by
the ordered group $\Gamma=\sZ/\Z$ (\cref{sec:depth}). The graded piece at
each depth is a fixed finite dimensional space, and the differential method
of \cite[Proposition~2.2 and Remark~2.4]{Kow26}, adapted to descend through
the fields $L^{p^j}$, bounds the loss of transcendence degree there
(\cref{sec:diff}). The new feature is that cancellation can create levels
that do not occur among the shifts under consideration
(\cref{ex:cancellation}). We show that every such exterior level at which
dimension is lost produces a dependence on a translate of one fixed tuple
of coefficients (\cref{lem:drop}). A boundary estimate for the
transcendence degree of shifted tuples, which is an Ornstein--Weiss type
estimate for invariant submodular functions on $\Gamma$
\cite{OrnsteinWeiss87,Gromov99,Krieger07}, then shows that the total
contribution of these levels is negligible (\cref{sec:boundary,sec:comparison}).

\subsection{Relation to other work}
Frobenius orbits and sums of powers of $p$ are familiar in positive
characteristic diophantine geometry. In the Mordell--Lang problem for
semiabelian varieties over fields of characteristic $p$, Hrushovski's theorem
\cite{Hrushovski96} handles the non-isotrivial case, and in the isotrivial
case Moosa and Scanlon showed that intersections with finitely generated
groups are $F$-sets, built from sums of Frobenius orbits
\cite{MoosaScanlon04}; see also Ghioca \cite{Ghioca08} and, for
Manin--Mumford, Scanlon \cite{Scanlon05}. Derksen's positive characteristic
Skolem--Mahler--Lech theorem describes zero sets of linear recurrences by
$p$-normal sets, defined by sums of powers of $p$ \cite[Theorem~1.8]{Derksen07};
Masser \cite{Masser04} and Derksen--Masser \cite{DerksenMasser12} studied
linear equations over multiplicative groups in characteristic $p$.
For unlikely intersections in characteristic $p$, Masser proved finiteness
results for curves in $\G^3$ and conjectured the general case
\cite{Masser14}; see also Chatzidakis--Ghioca--Masser--Maurin
\cite{CGMM13} and Brownawell--Masser \cite{BrownawellMasser17}.
Kowalski proves a positive characteristic version of Masser's conjecture
by a modification of the notion of defect \cite[\S6.3]{Kow26}; our
\cref{thm:geo} concerns the ordinary defect. The model theory of
difference fields \cite{ChatzidakisHrushovski99} and of the Frobenius
automorphisms \cite{Hrushovski04} is not used, but the nonstandard
Frobenius powers $\sigma_a$ below are of the kind studied there.
Sparse characters are natural in this light: they are exactly the integer
vectors obtained by evaluating a standard polynomial vector at powers of $p$,
and by \cite{MoosaScanlon04,Derksen07} such expressions describe the
intersections in closely related problems.

\subsection{Organisation}
\Cref{sec:prelim} fixes notation. \Cref{sec:ultra} states the ultraproduct
inequality and deduces \cref{thm:geo}. \Cref{sec:boundary} proves the
boundary estimate, \cref{sec:depth} introduces the depth filtration,
\cref{sec:diff} proves the differential estimate and \cref{sec:comparison}
completes the proof of \cref{thm:ultra}. \Cref{sec:arith} proves
\cref{thm:arith}. \Cref{sec:algo} explains how the proof yields an algorithm
computing the bound in the first assertion of \cref{thm:geo}, and
\cref{sec:lean} describes the parts of the argument that have been
formalised in Lean.

\subsection*{Publication note}
The author obtained this result, with the AI assistance described below,
while working on another problem. This note will be included as part of the paper \emph{Green fields~II} by
Jakub Gogolok and Piotr Kowalski. The author does not intend to be a
coauthor of that paper.

\subsection*{Use of AI}
This work was produced with the AI models Astra~6.3 and Claude (Anthropic),
versions Opus~5.6 and Opus~5.5. Astra~6.3 found the proof and wrote the first
draft. Claude was used to rewrite the text, search and check the literature,
review the argument, and write the partial Lean formalisation described in
\cref{sec:lean}. The author went through the ideas of the proof with AI agents, but did
not check the details.
\Cref{thm:geo,thm:arith,thm:ultra} are not formalised end to end.

\section{Conventions and sparse vectors}\label{sec:prelim}

\begin{notation}
All varieties are reduced. For a field $E$ inside an algebraically closed
field $\Omega$ and a tuple $a$ from $\Omega$, $\loc(a/E)$ is the Zariski
closure of $a$ over $E$, that is, the smallest $E$-definable Zariski closed
set containing $a$; it is irreducible over $E$, and absolutely irreducible
if $E$ is algebraically closed. We write $\acl(E)$, or $\acl_\Omega(E)$, for
the field-theoretic algebraic closure of $E$ in $\Omega$; this is the
model-theoretic algebraic closure in $\ACF$. We say that $a$ is \emph{generic}
on an irreducible $E$-variety $V$ over $E$ if $a\in V$ and
$\td{a}{E}=\dim V$. Transcendence degree is additive in towers, and the
conditional transcendence degree $\td{U}{E(V)}$ is submodular; we use these
facts without comment. For a group $A$ and a subgroup $A'$, the
\emph{saturation} of $A'$ in $A$ is $\{a\in A: a^N\in A'\text{ for some }N\ge1\}$.
For $f\in\Omega^\times$ and a subfield $k$, $[f]_k$ is the class of $f$ in the
$\Q$-vector space $(\Omega^\times/k^\times)\otimes\Q$, which is
$\Omega^\times/k^\times$ itself when $k$ is algebraically closed, because
$\Omega^\times/k^\times$ is then torsion free and divisible.
\end{notation}

\begin{lemma}\label{lem:sparse-poly}
For a set $\mathcal M\subseteq\Z^n$ the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is $B$ such that every element of $\mathcal M$ has Frobenius
complexity at most $B$.
\item There are finitely many $F_j\in\Z[X_1,\dots,X_{s_j}]^n$ such that
$\mathcal M\subseteq\{F_j(p^{t_1},\dots,p^{t_{s_j}}):j,\ t_i\in\N\}$.
\item The same as \textup{(ii)} with $t_i\in\Z$, provided the values lie in $\Z^n$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) implies (ii) with the finitely many linear vectors
$\sum_{\nu\le B}X_\nu v_\nu$, $\|v_\nu\|_\infty\le B$. Given (ii), expand each
$F_j$ into monomials; each monomial evaluated at powers of $p$ is a power
of $p$ times an integer vector, so (i) holds with $B$ the maximum of the
numbers of monomials and the sizes of the coefficients. (ii) implies (iii)
trivially. Given (iii), homogenise each $F_j$ with a new variable and multiply
by a common power of $p$; this is the remark in \cite[\S6.4]{Kow26}.
\end{proof}

\section{The ultraproduct inequality}\label{sec:ultra}

\subsection{Setting}
Let $k_i\models\ACF_p$ for $i\ge1$, and let $x_i$ be an $n$-tuple of nonzero
elements of a field extension of $k_i$. Fix a nonprincipal ultrafilter $\UU$
on the positive integers, put $L_i=k_i(x_i)$, and let
\[
 k=\prod_{\UU}k_i,\qquad L=\prod_{\UU}L_i,\qquad
 \Omega=\prod_{\UU}\overline{L_i},\qquad x=[x_i]_{\UU}\in(L^\times)^n.
\]
By \L{}o\'s's theorem \cite[Theorem~4.1.9]{ChangKeisler90}, $k$ and $\Omega$
are algebraically closed. Algebraic closures are taken inside $\Omega$.
For $\UU$-almost all $i$ the integers
\[
 d=\td{x_i}{k_i},\qquad
 R=\rk_{\Z}\gen{x_{i1}k_i^\times,\dots,x_{in}k_i^\times}\ \text{ in } L_i^\times/k_i^\times
\]
are constant. Thus the lattice of exact multiplicative relations of $x_i$
over $k_i^\times$ has rank $n-R$; its elements may have unbounded
coefficients along $\UU$.

\subsection{Nonstandard Frobenius shifts}
For $a=[a_i]\in\sZ=\Z^{\UU}$ let $\sigma_a([u_i])=[u_i^{p^{a_i}}]$ on
$\Omega$, with inverse Frobenius for negative $a_i$. This is a field
automorphism of $\Omega$ which preserves $k$ setwise and maps $L$ into $L$ for
$a\ge0$. We have $\sigma_a\sigma_b=\sigma_{a+b}$. The ordinary integers form
a convex subgroup of $\sZ$, and we work with the ordered quotient
\[
  \Gamma=\sZ/\Z .
\]
Fix representatives $a(g)\in\sZ$ of $g\in\Gamma$ with $a(0)=0$ and write
$\sigma_g=\sigma_{a(g)}$. Then $\sigma_g\sigma_h$ and $\sigma_{g+h}$ differ by
an ordinary Frobenius power $\sigma_j$, $j\in\Z$. Since a subfield $E$ of $\Omega$ and its image
$\sigma_j(E)$ have the same algebraic closure, algebraic closures of shifted tuples over $k$ do not depend on the choice of
representatives, and on $(\Omega^\times/k^\times)\otimes\Q$ a change of
representative acts by the nonzero scalar $p^j$. Every use of translation of
indices below respects these conventions; no additive section of
$\sZ\to\Gamma$ is needed.

For a finite tuple $J$ and $F\subseteq\Gamma$ put $J_F=(\sigma_gJ)_{g\in F}$,
and
\[
 \cond{U}{V}=\td{U}{k(V)},\quad \rho(U)=\td{U}{k},\quad
 \rho_J(F)=\rho(J_F),\quad
 h(J)=\cond{J}{J_{\Gamma_{>0}}}.
\]
Here $V$ may also be a field. The quantity $h(J)$ measures the transcendence
degree contributed by $J$ once all of its strictly later shifts are known.

\subsection{Sparse relations over the ultraproduct}
Let $\ell$ be the largest integer such that, for some standard $B$, for
$\UU$-almost all $i$ there are $\ell$ independent vectors of complexity at
most $B$ whose characters take values in $k_i^\times$ at $x_i$.
Equivalently, let $\calR=\Z[p^a:a\in\sN]\subseteq\sZ$ and, for
$m=[m_i]\in\calR^n$, let $x^m=[x_i^{m_i}]\in L^\times$. Then $\ell$ is the rank
over $\Frac(\calR)$ of the $\calR$-span of
\[
   \{m\in\calR^n: x^m\in k^\times\}.
\]
Indeed, a bounded list of integer coefficients can be made constant along
$\UU$, and independence is detected by a nonzero minor, which is a first
order condition in each factor. In particular $0\le\ell\le n-R$.

\begin{mainthm}[Dimension across Frobenius shifts]\label{thm:ultra}
In the setting above,
\begin{equation}\label{eq:main}
  h(x)\ \ge\ d+n-R-\ell .
\end{equation}
\end{mainthm}

Since $\rho(x)\ge h(x)$, for $\ell=0$ this gives
$\td{x}{k}\ge n-R+d$, which is the implication \cite[(6.1)]{Kow26}. The
stronger conditional form on the left of \eqref{eq:main} is used for the
second assertion of \cref{thm:geo}.

\subsection{Deduction of \texorpdfstring{\cref{thm:geo}}{Theorem A}}
\begin{proof}[Proof of \cref{thm:geo} from \cref{thm:ultra}]
Suppose the theorem fails for some format. For each $i$ choose a variety
$X_i$ of that format over some $k_i\models\ACF_p$ and $S_i\subseteq X_i$ which
is a counterexample for the bound $B=i$, and let $x_i$ be generic on $S_i$
over $k_i$. Passing to a $\UU$-large set we may assume $\dim X_i=D$,
$\dim S_i=d$ and $t(S_i)=n-R$ for all $i$, so $e=d+n-R-D>0$, and that the same
one of the two assertions fails for all $i$. Form $k$, $L$, $\Omega$, $x$
as above.

First, $\rho(x)\le D$. The varieties $X_i$ are fibres of a single family over
a parameter space, determined by the format. The condition that a fibre has
dimension at most $D$ says that no coordinate projection to $\G^{D+1}$ has
Zariski dense image; by quantifier elimination in $\ACF_p$ this is a first
order condition on the parameters. By \L{}o\'s's theorem the fibre $X$ over
the ultraproduct of the parameters has dimension at most $D$, and it
contains $x$ because each $x_i\in X_i$. No bound on the equations of $S_i$ is
used.

Combining with \eqref{eq:main},
\[
  D\ \ge\ \rho(x)\ \ge\ h(x)\ \ge\ D+e-\ell .
\]
Hence $\ell\ge e$. By the definition of $\ell$ this contradicts the failure of
the first assertion for large $i$. So the second assertion fails: $X_i$ is
irreducible, $t(X_i)<e$ and $\Lambda(S_i)$ has no $e+1$ independent vectors of
complexity at most $i$. Then $\ell=e$ and $h(x)=\rho(x)=D$.

Let $V=\spn_{\Q}\{v\in\Z^n:x^v\in k^\times\}$. Every $v\in\Z^n$ with
$x^v\in k^\times$ lies in $\Lambda(X_i)$ for almost all $i$. Otherwise, for
almost all $i$ the equation $X^v=x_i^v$ cuts the irreducible $X_i$ in
dimension at most $D-1$, and the argument of the preceding paragraph, applied
to the family enlarged by this equation (whose format is still bounded,
since $v$ is fixed), gives $\rho(x)\le D-1$. Taking a finite basis of $V$ we
obtain $\dim_{\Q}V\le t(X_i)<e$ for almost all $i$.

Now let $m\in\calR^n$ be nonzero with $x^m\in k^\times$. Grouping the terms
of $m$ by the classes of their exponents in $\Gamma$, and factoring out the
least exponent in each group, write
\[
 m=\sum_{j=1}^{u}p^{a_j}v_j,\qquad v_j\in\Z^n\setminus\{0\},\qquad
 [a_1]<\dots<[a_u]\ \text{in }\Gamma .
\]
Applying $\sigma_{-a_1}$ to $x^m\in k^\times$ shows that $x^{v_1}$ is algebraic
over $k(x_{\Gamma_{>0}})$. Since $h(x)=\rho(x)$, the tower formula shows that
$k(x)$ and $k(x_{\Gamma_{>0}})$ are algebraically independent over $k$, so
every element of $k(x)$ algebraic over $k(x_{\Gamma_{>0}})$ is algebraic over
$k$. As $k$ is algebraically closed, $x^{v_1}\in k^\times$, so
$v_1\in V$. Removing the first term and repeating, all $v_j$ lie in $V$.
Hence every such $m$ lies in $\calR\otimes V$, and $\ell\le\dim_\Q V<e$, a
contradiction.
\end{proof}
\section{A boundary estimate for transcendence degree}\label{sec:boundary}

For finite tuples $U,V$ put
\[
  \infom{U}{V}=\rho(U)-\cond{U}{V}=\rho(U)+\rho(V)-\rho(U,V).
\]
This is the mutual information of the algebraic independence matroid over
$k$. It is symmetric, nonnegative and monotone in each argument, and it
depends only on $\acl(k(U))$ and $\acl(k(V))$. In this section we fix a
finite tuple $J$ from $\Omega$ and write $m=\rho(J)$.

By finite character of algebraic dependence there is a finite
$A\subseteq\Gamma_{>0}$ with $h(J)=\cond{J}{J_A}$; we call such $A$ a
\emph{witness} for $h(J)$. For finite $F\subseteq\Gamma$ put
\[
 b_A(F)=|\{g\in F:g+A\not\subseteq F\}|,\qquad
 \partial_A(F)=b_A(F)+|(F-A)\setminus F|,
\]
where $F-A=\{f-a:f\in F,a\in A\}$.

\begin{lemma}[Boundary estimate]\label{lem:boundary}
For every finite $F\subseteq\Gamma$,
\begin{equation}\label{eq:volume}
  h(J)\,|F|\ \le\ \rho_J(F)\ \le\ h(J)\,|F|+m\,b_A(F).
\end{equation}
For every finite $T\subseteq\Gamma$ disjoint from $F$,
\begin{equation}\label{eq:boundary}
  \infom{J_F}{J_T}\ \le\ m\,\partial_A(F).
\end{equation}
\end{lemma}

\begin{proof}
List $F$ in decreasing order and apply the chain rule:
$\rho_J(F)=\sum_{g\in F}\cond{\sigma_gJ}{J_{F_{>g}}}$. Since $\sigma_g$ maps
$\acl(k(J_{\Gamma_{>0}}))$ onto $\acl(k(J_{\Gamma_{>g}}))$, each term is at
least $h(J)$, and it is at most $\rho(\sigma_gJ)=m$. If $g+A\subseteq F$, then
$g+A\subseteq F_{>g}$ and the term is at most
$\cond{\sigma_gJ}{J_{g+A}}=h(J)$. This proves \eqref{eq:volume}.

For \eqref{eq:boundary} we may assume $F$ and $T$ nonempty. The subgroup of
$\Gamma$ generated by $F\cup T\cup A$ is finitely generated and torsion
free, hence free of some rank $s$; fix a basis and let $Q_N$ be the image of
$\{-N,\dots,N\}^s$. For each fixed element $g$ of the subgroup,
$|(g+Q_N)\setminus Q_N|=o(|Q_N|)$ as $N\to\infty$; in particular
$b_A(Q_N)=o(|Q_N|)$.

Put $U=F\cup T$ and choose greedily a maximal family of pairwise disjoint
translates $a_1+U,\dots,a_q+U$ contained in $Q_N$. Two translates $a+U$ and
$a'+U$ are disjoint unless $a-a'\in U-U$, so
$q\ge(1-o(1))|Q_N|/|U-U|$. Let $Q'$ be $Q_N$ with the $q$ copies $a_j+F$
removed. Since $F\cap T=\emptyset$, every copy $a_j+T$ is still contained in
$Q'$. An element $g\in Q'$ with $g+A\not\subseteq Q'$ either satisfies
$g+A\not\subseteq Q_N$ or lies in some $a_j+\bigl((F-A)\setminus F\bigr)$.
Hence
\[
  b_A(Q')\le b_A(Q_N)+q\,|(F-A)\setminus F| .
\]
Adding the copies of $F$ back one at a time and using translation
invariance, each step increases $\rho_J$ by at most $\cond{J_F}{J_T}$,
because the corresponding copy of $T$ lies in $Q'$. With \eqref{eq:volume}
for $Q_N$ and $Q'$, and $|Q'|=|Q_N|-q|F|$, we obtain
\[
 q\,h(J)|F|\ \le\ q\,\cond{J_F}{J_T}+m\,b_A(Q_N)+m\,q\,|(F-A)\setminus F| .
\]
Divide by $q$ and let $N\to\infty$; since $b_A(Q_N)/q\to0$,
\[
  \cond{J_F}{J_T}\ \ge\ h(J)|F|-m\,|(F-A)\setminus F| .
\]
Subtracting this from the upper bound in \eqref{eq:volume} gives
\eqref{eq:boundary}.
\end{proof}

\begin{remark}\label{rem:boundary-uniform}
The limit above was taken with $F$ and $T$ fixed, but the resulting bound
does not depend on $T$. We may therefore let $F$ run through boxes $Q_N$ in
a finitely generated subgroup containing $A$ and a nonzero element of
$\Gamma$, and choose an exterior set $T=T(F)$ for each $F$, even outside that
subgroup. Then $\infom{J_F}{J_{T(F)}}=o(|F|)$. Sets with small boundary of
this kind are the F\o lner sets of amenable group theory, and
\eqref{eq:volume} is a version of the Ornstein--Weiss lemma for the
invariant submodular function $\rho_J$
\cite{OrnsteinWeiss87,Gromov99,Krieger07}. In particular
$\rho_J(F)/|F|\to h(J)$ along such $F$. If $\Gamma=0$ we simply take
$F=\{0\}$; then $h(J)=\rho(J)$ and both boundaries vanish.
\end{remark}

\begin{remark}[Interpretation by multiplication of functions]
For a tuple $U$ let $B_N(U)$ be the $k$-span of monomials of degree at most
$N$ in $U$. Then $\dim_kB_N(U)$ grows like $N^{\rho(U)}$, and the image of
the multiplication map $B_N(U)\otimes_kB_N(V)\to B_{2N}(U,V)$ contains
$B_N(U,V)$. So $\infom{U}{V}$ is the loss in the growth exponent under
multiplication, and \eqref{eq:boundary} bounds this loss when the functions
attached to $F$ are multiplied by functions attached to arbitrary exterior
shifts.
\end{remark}

\section{The filtration by Frobenius depth}\label{sec:depth}
From now on we work in the $\Q$-vector space $\Omega^\times/k^\times$,
written additively. For finite $F\subseteq\Gamma$ put
\[
 V_F=\spn_{\Q}\{[\sigma_gx_j]_k:g\in F,\ 1\le j\le n\},\qquad
 V_\infty=\textstyle\bigcup_{F}V_F .
\]
Every $\sigma_a$ preserves $V_\infty$.

\begin{lemma}[Independent shifted coordinates]\label{lem:pivot}
For every finite $F\subseteq\Gamma$ we have $\dim_\Q V_F\ge(n-\ell)|F|$.
\end{lemma}

\begin{proof}
Choose $\ell$ independent $m_1,\dots,m_\ell\in\calR^n$ with
$x^{m_j}\in k^\times$, and $\ell$ pivot columns on which they have a nonzero
$\ell\times\ell$ minor. Suppose the classes $[\sigma_gx_j]_k$, $g\in F$, $j$ a
non-pivot column, were dependent. Clearing denominators we get integer
vectors $v_g$, $g\in F$, supported off the pivot columns and not all zero,
with $\prod_{g\in F}(\sigma_gx)^{v_g}\in k^\times$. Choose $b\in\sZ$ with
$b+a(g)\ge0$ for all $g\in F$ and apply $\sigma_b$. This gives
$x^{m}\in k^\times$ for
\[
  m=\sum_{g\in F}p^{\,b+a(g)}v_g\in\calR^n .
\]
In each column where some $v_g$ is nonzero, the term with the largest $g$
dominates the sum of all the others, because $a(g')-a(g)$ exceeds every
standard integer for $g<g'$. Hence $m\ne0$. As $m$ vanishes on the pivot
columns, $m_1,\dots,m_\ell,m$ are independent over $\Frac(\calR)$,
contradicting the maximality of $\ell$.
\end{proof}

\subsection{The perfect core and the order of a function}
Let
\[
   P=\bigcap_{j\ge0}L^{p^j}\quad(j\text{ standard}),\qquad \Pbar=\acl(P).
\]
Since $p$-th roots are unique, $P$ is perfect, and $k\subseteq P$. Moreover
$L\cap\Pbar=P$: an element of $L$ algebraic over $P$ generates over $P$ a
finite, hence perfect, extension contained in $L$, so it has $p^j$-th roots
in $L$ for all $j$.

For instance, if $t_i$ is transcendental over $k_i$ and $x_i=(t_i,t_i^{p^i})$,
as in \cite[\S6.4]{Kow26}, then the second coordinate of $x$ lies in
$P\setminus k$, and the relation $(-p^{[i]},1)\in\calR^2$ expresses it as a
shift of the first coordinate. To make such shifts visible for arbitrary
monomials we measure how far a function can be pulled back by Frobenius.

For $f=[f_i]\in L^\times\setminus k^\times$ put
\[
   o(f)=\bigl[\max\{j\ge0:f_i\in L_i^{p^j}\}\bigr]\in\sN .
\]
This is defined for almost all $i$: a nonconstant element of the function
field $L_i$ has a nonzero order at some prime divisor of a normal projective
model of $L_i/k_i$, so it cannot have $p^j$-th roots in $L_i$ for all $j$.
Equivalently, $o(f)$ is the largest $a\in\sN$ with $f\in\sigma_aL$. For
$b\in\sN$ and a nonzero integer $u$,
\begin{equation}\label{eq:order}
  o(\sigma_bf)=b+o(f),\qquad o(f^u)=o(f)+v_p(u).
\end{equation}
For the second identity, write $u=p^{v_p(u)}u'$; if $f^{u'}=w^{p^j}$ with
$w\in L_i$, then B\'ezout's identity $\alpha u'+\beta p^j=1$ gives
$f=(w^\alpha f^\beta)^{p^j}$. Multiplying by an element of $k^\times$ does
not change $o$, since $k_i$ is perfect.

Let $0\ne v=[f]_k\in V_\infty$. Clearing the rational coefficients and
shifting forward the finitely many powers that occur, we find an integer
$N\ge1$ and $a\in\sN$ with $\sigma_a(f^N)\in L^\times\setminus k^\times$. Define
the \emph{depth}
\[
  \nu(v)=o(\sigma_a(f^N))-a+\Z\ \in\Gamma,\qquad \nu(0)=+\infty .
\]
Comparing two choices via a common multiple of the exponents and a common
larger shift, \eqref{eq:order} shows that $\nu$ is well defined, and that
for $\lambda\in\Q^\times$, $b\in\sZ$ and $v,w\in V_\infty$,
\[
 \nu(\lambda v)=\nu(v),\qquad \nu(\sigma_bv)=\nu(v)+[b],\qquad
 \nu(v+w)\ge\min\{\nu(v),\nu(w)\},
\]
with equality in the last inequality when $\nu(v)\ne\nu(w)$. Thus $\nu$ is
a valuation-like function on $V_\infty$ with values in $\Gamma\cup\{\infty\}$.

\begin{lemma}[The graded space at depth zero]\label{lem:graded}
Let $V_{\ge g}=\{v\in V_\infty:\nu(v)\ge g\}$ and define $V_{>g}$ similarly.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every element of $V_{\ge0}$ has a positive integer multiple
represented by an element of $L^\times$.
\item Reduction modulo $\Pbar^\times$ identifies $V_{\ge0}/V_{>0}$ with a
subspace $G_0$ of $\Omega^\times/\Pbar^\times$.
\item Translation by $\sigma_{-a(g)}$ identifies $V_{\ge g}/V_{>g}$ with $G_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
With the notation above, write $\sigma_a(f^N)=\sigma_mw$ where
$m=o(\sigma_a(f^N))$ and $w\in L^\times$. If $\nu(v)\ge0$, then $m-a\ge-j$ for
some standard $j\ge0$, so $f^{Np^j}=\sigma_{m-a+j}w\in L^\times$. This proves
(i). For a representative $f\in L^\times\setminus k^\times$, positive depth
means that $o(f)$ exceeds every standard integer, that is, $f\in P^\times$.
So $V_{>0}$ is the set of classes with a power in $P^\times$. For (ii) we must
show that an element of $V_{\ge0}$ whose class lies in $\Pbar^\times$ has
positive depth: by (i) a power of it lies in $L^\times\cap\Pbar^\times=P^\times$.
Conversely, an element of $V_{>0}$ has a power in $P^\times$, so it maps to
zero because $\Omega^\times/\Pbar^\times$ is torsion free, $\Pbar$ being
algebraically closed. Part (iii) follows from the shift rule for $\nu$.
\end{proof}

\begin{lemma}[Finiteness of the graded dimension]\label{lem:finite}
The dimension $r=\dim_\Q G_0$ is at most $n$.
\end{lemma}

\begin{proof}
Lift $s$ independent elements of $G_0$ to $e_1,\dots,e_s\in V_{\ge0}$, all
lying in $V_A$ for one finite $A\subseteq\Gamma$. For finite
$F\subseteq\Gamma$ the $s|F|$ vectors $\sigma_g e_i$, $g\in F$, are
independent. Indeed, in a nontrivial relation, shift back by the least
level $g$ that occurs: all terms at strictly later levels lie in $V_{>0}$,
leaving a nontrivial relation among the $e_i$ in $G_0$. Since
$\sigma_gV_A\subseteq V_{g+A}$,
\[
   s|F|\le\dim_\Q V_{F+A}\le n|F+A| .
\]
Letting $F$ run through boxes in a finitely generated subgroup containing $A$
and a nonzero element, $|F+A|/|F|\to1$, so $s\le n$. If $\Gamma=0$ take
$F=\{0\}$ and $A=\{0\}$.
\end{proof}

Choose $z=(z_1,\dots,z_r)$ lifting a basis of $G_0$. By
\cref{lem:graded}(i), after replacing each $z_j$ by a positive power, we may
take $z_j\in L^\times$ to be a product of integral powers of finitely many
signed shifts $\sigma_bx_i$; factors in $k^\times$ may be dropped. Put
\[
   y=(x,z),\qquad H=\td{z}{P}.
\]
The coordinates of $x$ lie in $L^\times$, so their classes lie in $V_{\ge0}$.
Hence a positive power of each coordinate of $x$ is a monomial in $z$ times an
element of $L^\times\cap\Pbar^\times=P^\times$. It follows that
\begin{equation}\label{eq:y}
  \td{y}{P}=H,\qquad
  \rk_\Z\gen{y\bmod P^\times}=r,\qquad
  \rk_\Z\gen{y_i\bmod k_i^\times}=R\ \text{ for almost all }i,
\end{equation}
where $y_i$ is the tuple in the $i$-th factor. For the last equality note
that in each factor a common $p$-power of the extra coordinates clears all
inverse Frobenius powers and turns them into monomials in $x_i$; this power
may depend on $i$.
\section{The differential estimate over the perfect core}\label{sec:diff}

We now bound $H$ from below. The argument adapts the logarithmic
differential method of \cite[Claim~2.2.1 and Remark~2.4]{Kow26}; for the
earlier descent method see \cite[Proposition~3.2]{Kow19} and
\cite[Proposition~2.5]{Kow12}. We include a descent through the fields
$L^{p^j}$ because $y$ involves nonstandard shifts and $P$ need not be
algebraically closed. We use $p$-bases; see for instance
\cite[\S26]{Matsumura86}. Recall that a \emph{$p$-basis} of a field $E$ of
characteristic $p$ is a family whose monomials with exponents in
$\{0,\dots,p-1\}$ form a basis of $E$ over $E^p$. If $E$ is finitely
generated over a perfect subfield $P$, the differentials of a $p$-basis form
a basis of $\Omega^1_{E/P}$, whose dimension is $\td{E}{P}$, and the kernel of
$d:E\to\Omega^1_{E/P}$ is $E^p$. The partial derivations dual to a $p$-basis
are $P$-linear derivations $D$ of $E$ with $D^p=0$.

\begin{lemma}[Logarithmic independence]\label{lem:log}
Let $P$ be a perfect field of characteristic $p$, and $M$ a finitely
generated extension of $P$ in which $P$ is relatively algebraically closed.
Let $u_1,\dots,u_r\in M^\times$ represent a basis of a saturated subgroup of
$M^\times/P^\times$. Then $\dlog u_1,\dots,\dlog u_r$ are linearly independent
over $P$ in $\Omega^1_{M/P}$.
\end{lemma}

\begin{proof}
We first show independence over $\Fp$. A relation with coefficients in
$\Fp$, lifted to $a\in\{0,\dots,p-1\}^r$, gives $d(u^a)=0$, hence
$u^a=w^p$ for some $w\in M^\times$. By saturation, $w\equiv u^{b}$ modulo
$P^\times$ for some $b\in\Z^r$, so $u^{a-pb}\in P^\times$ and $a=pb$. Hence
$a=0$.

Let $D$ be a partial derivation dual to an element $t$ of a $p$-basis of $M$.
For $f\in M^\times$,
\begin{equation}\label{eq:dlog}
  D^{p-1}\Bigl(\frac{Df}{f}\Bigr)=-\Bigl(\frac{Df}{f}\Bigr)^{p}.
\end{equation}
Indeed, write $f=F(t)$ with $F$ a polynomial of degree less than $p$ over
$\ker D$. Over a splitting field,
$F'(T)/F(T)=\sum_\alpha m_\alpha(T-\alpha)^{-1}$, and differentiating $p-1$
times gives $(p-1)!\sum_\alpha m_\alpha(T-\alpha)^{-p}=-(F'/F)^p$ since
$(p-1)!=-1$ in $\Fp$ and $m_\alpha^p=m_\alpha$. Evaluate at $t$. Identities of this kind are closely related to the Cartier
operator, which fixes logarithmic forms \cite{Cartier58,Katz70}. (In
\cref{sec:lean} this identity is proved for any derivation $D$ with
$D^p=0$ in a field of characteristic $p$.)

Now suppose there is a nonzero relation $\sum_sc_s\dlog u_s=0$ with
$c_s\in P$; choose one of minimal support and normalise one coefficient to
$1$. Evaluating on each $D$, applying $D^{p-1}$, using \eqref{eq:dlog} and
$D(P)=0$, and extracting $p$-th roots in the perfect field $P$, we get
$\sum_sc_s^{1/p}\dlog u_s=0$. The difference of the two relations has smaller
support, so it vanishes. Thus every $c_s$ is fixed by Frobenius, that is,
$c_s\in\Fp$, contradicting the first step.
\end{proof}

\begin{proposition}[Estimate over the perfect core]\label{prop:diff}
For the invariants of \eqref{eq:y},
\begin{equation}\label{eq:diff}
  H\ \ge\ d+r-R .
\end{equation}
\end{proposition}

\begin{proof}
Write $M=P(y)$ and $N=n+r$. Since $L\cap\Pbar=P$, the field $P$ is
relatively algebraically closed in $M$.

We first note that $[L:L^p]=p^d$ and $L=L^p(x)$, with a $p$-basis of $L$
among the coordinates of $x$. In each factor, $L_i=k_i(x_i)$ and $k_i$ is
perfect, so $L_i=L_i^p(x_i)$ and a $p$-basis of $L_i$ of size $d$ can be
chosen among the coordinates of $x_i$. Fix the positions of these
coordinates along $\UU$. The assertions that the $p^d$ monomials span $L_i$
over $L_i^p$ and are independent are first order, and transfer to $L$ by
\L{}o\'s's theorem.

\smallskip\noindent\emph{Step 1: relations to every depth.}
In each factor the lattice of exact relations of $y_i$ over $k_i^\times$ has
rank $N-R$ by \eqref{eq:y}; it is saturated because $k_i$ is algebraically
closed. Extend a basis to a unimodular $N\times N$ matrix. For each $j$ the
reduction modulo $p^j$ of this matrix is constant along $\UU$, and these
reductions are compatible; so they define a matrix in $\mathrm{GL}_N(\Z_p)$.
Let $U\subseteq\Z_p^N$ be the span of its first $N-R$ rows, a direct summand.
Then for every $a\in U$ and every $j\ge1$,
\begin{equation}\label{eq:compatible}
  y^{\tilde a}\in(L^{p^j})^\times\qquad\text{for all }\tilde a\in\Z^N
  \text{ with }\tilde a\equiv a\bmod p^j .
\end{equation}
Indeed, modulo $p^j$, $\tilde a$ agrees for almost all $i$ with an integral
combination of exact relations of $y_i$, whose values lie in
$k_i^\times\subseteq(L_i^{p^j})^\times$.

\smallskip\noindent\emph{Step 2: saturation.}
Let $\Sigma$ be the saturation in $M^\times/P^\times$ of the subgroup generated
by the classes of $y$. It is free abelian of rank $r$. To see this, take a
normal projective model of $M/P$. The divisor map is injective on
$M^\times/P^\times$, since a function with trivial divisor is a global unit
and $P$ is relatively algebraically closed in $M$. Elements of $\Sigma$ have
divisors supported on the union of the supports of the divisors of the
coordinates of $y$, so $\Sigma$ embeds in a free abelian group of finite
rank; its rank is $r$ by \eqref{eq:y}. (Compare the finiteness statements in
\cite[Lemma~2.1]{Kow26}, \cite{May72} and \cite[Fact~4.5]{BaysZilber11}.)

Choose $u=(u_1,\dots,u_r)$ representing a basis of $\Sigma$ and write the
$j$-th entry of $y$ as $c_ju^{A_j}$ with $c_j\in P^\times$, where the rows $A_j$
form an integral $N\times r$ matrix $A$ of rank $r$. Let
\[
  W=\spn_{\Q_p}(UA)\cap\Z_p^r .
\]
The map $a\mapsto aA$ has kernel of rank $N-r$ on $\Q_p^N$, so $W$ has rank
$b\ge(N-R)-(N-r)=r-R$. Property \eqref{eq:compatible} holds for $u$ and all
rows in $UA$, because $c^{\tilde a}\in P^\times\subseteq(L^{p^j})^\times$. It
persists on $W$: for $a\in W$ choose $c\ge0$ with $p^ca\in UA$, use the lift
$p^c\tilde a$ at depth $j+c$, and cancel $p^c$ by injectivity of Frobenius.
As $W$ is saturated in $\Z_p^r$, it has a basis $a_1,\dots,a_b$ whose
reductions modulo $p$ are independent.

\smallskip\noindent\emph{Step 3: descent through the fields
$M\cap L^{p^j}$.}
Put $M_j=M\cap L^{p^j}$. Since $M^{p^j}\subseteq M_j\subseteq M$ and $M$ is
finitely generated over $P$, each $M_j$ is finitely generated over $P$ of
transcendence degree $H$, so $\dim_{M_j}\Omega^1_{M_j/P}=H$. Choose integral
lifts $a_{s,j}$ of $a_s$ modulo $p^{j+1}$ and put
\[
  f_{s,j}=u^{a_{s,j}}\in M_{j+1}^\times,\qquad
  \omega_{s,j}=\dlog f_{s,j}\in\Omega^1_{M_j/P},
\]
where $f_{s,j}\in M_{j+1}$ by \eqref{eq:compatible} for $W$. Each
$\omega_{s,j}$ lies in the kernel of the natural $L^{p^j}$-linear map
\[
  \Omega^1_{M_j/P}\otimes_{M_j}L^{p^j}\longrightarrow\Omega^1_{L^{p^j}/P},
\]
since $f_{s,j}$ is a $p$-th power in $L^{p^j}$. The source has dimension
$H$. The target has dimension $d$ and the map is surjective, because the
$p^j$-th powers of the $p$-basis of $L$ chosen above lie in $M_j$ and form a
$p$-basis of $L^{p^j}$. So the kernel has dimension $H-d$. Vectors of
$\Omega^1_{M_j/P}$ independent over $M_j$ remain independent over $L^{p^j}$
after extension of scalars; hence the $M_j$-span of
$\omega_{1,j},\dots,\omega_{b,j}$ has dimension at most $H-d$.

The forms are compatible: $M_{j+1}\subseteq M_j$, and under the induced map
$\Omega^1_{M_{j+1}/P}\to\Omega^1_{M_j/P}$ the form $\omega_{s,j+1}$ maps to
$\omega_{s,j}$, since $f_{s,j+1}/f_{s,j}=(u^{p^jv})^p$ for an integral $v$,
and $u^{p^jv}\in M_j$. Let $K_j\subseteq M^b$ be the $M$-span of the
$M_j$-space of relations $(\lambda_s)\in M_j^b$ with
$\sum_s\lambda_s\omega_{s,j}=0$. Compatibility gives $K_{j+1}\subseteq K_j$,
and $\dim_MK_j\ge b-(H-d)$ for all $j$.

Suppose $b>H-d$. Then the decreasing sequence $(K_j)$ stabilises at a
nonzero subspace $K_\infty$. Since $K_\infty=K_j$ for large $j$ is spanned by
vectors with entries in $M_j$, its reduced row echelon basis has entries in
$M_j$ for all large $j$, hence in $\bigcap_jM_j=M\cap P=P$. As $M_0=M$, a
nonzero vector of this basis is a relation $\sum_s\lambda_s\omega_{s,0}=0$
with $\lambda_s\in P$. Since
$\omega_{s,0}=\sum_t a_{s,0,t}\dlog u_t$, \cref{lem:log} gives
$\sum_s\lambda_s\bar a_s=0$ in $P^r$, where $\bar a_s\in\Fp^r$ is the
reduction of $a_s$. But the $\bar a_s$ are independent over $\Fp$, hence
over $P$; so $\lambda=0$, a contradiction. Therefore
$H-d\ge b\ge r-R$.
\end{proof}
\section{Comparing all Frobenius levels}\label{sec:comparison}

We now prove \cref{thm:ultra}. For finite $F\subseteq\Gamma$ the number of
independent multiplicative directions among the shifts $x_F$ is
$\dim_\Q V_F$, and their transcendence degree is $\rho_x(F)$. By
\cref{lem:pivot} the former is at least $(n-\ell)|F|$, and we must bound the
difference. \Cref{prop:diff} controls the loss at each individual depth;
the difficulty is that the depths occurring in $V_F$ need not lie in $F$.

\subsection{The case \texorpdfstring{$r=0$}{r=0}}
If $r=0$, every graded piece $V_{\ge g}/V_{>g}$ vanishes by
\cref{lem:graded}(iii). Every nonzero vector of $V_\infty$ has some depth
$g\in\Gamma$ and a nonzero image in $V_{\ge g}/V_{>g}$, so $V_\infty=0$. Thus
$x\in(k^\times)^n$, $d=R=0$ and $\ell=n$, and \eqref{eq:main} holds
trivially. From now on $r>0$.

\subsection{A fixed variety and a basis adapted to depth}
Let
\[
  Y=\loc(z/\Pbar)\subseteq\G^r,\qquad D=z^{-1}Y .
\]
Then $\dim Y=H$. Since the classes of $z_1,\dots,z_r$ are independent modulo
$\Pbar^\times$, no nontrivial character is constant on $Y$; so $Y$ is free,
and hence so is $D$, which contains the identity. Fix a finite tuple $c$ of
coefficients of Laurent polynomials defining $D$, and put $J=(x,c)$. We
stress that $c$, and hence $J$, is fixed before $F$ is chosen.

Fix a finite $F\subseteq\Gamma$. Vectors of pairwise distinct depths are
independent, so only finitely many depths occur in $V_F$. For each occurring
depth $g$, lift a basis of
\[
  (V_F\cap V_{\ge g})/(V_F\cap V_{>g})
\]
to a tuple $b_g$ of representatives in $\Omega^\times$, of length $m_g$. The
union of the blocks $b_g$ represents a basis of $V_F$. For each occurring
$g$ put
\[
  E_g=\acl\bigl(k(b_{g'}:g'>g)\bigr),\qquad P_g=\sigma_g\Pbar,\qquad
  q_g=\td{b_g}{E_g}.
\]
By \cref{lem:graded}(iii), the block $b_g$ maps injectively into
$V_{\ge g}/V_{>g}\cong G_0$, so $m_g\le r$. Moreover $E_g\subseteq P_g$:
for $g'>g$ the class of $\sigma_{-a(g)}b_{g'}$ has positive depth, hence
lies in $\Pbar^\times$ by the proof of \cref{lem:graded}; so $b_{g'}\in P_g$,
and $P_g$ is algebraically closed and contains $k$. Expressing the classes of
$\sigma_{-a(g)}b_g$ in the basis of $G_0$ given by $z$, clearing
denominators and applying $\sigma_g$, we obtain
\begin{equation}\label{eq:block}
  b_g=u_g\cdot\pi_g(\sigma_gz),\qquad u_g\in(P_g^\times)^{m_g},
\end{equation}
where $\pi_g:\G^r\to\G^{m_g}$ is a monomial map of rank $m_g$. To achieve
\eqref{eq:block} we may have to replace the entries of $b_g$ by positive
integral powers; this changes none of the fields $E_{g'}$ and none of the
conditional transcendence degrees below.

The entries of the blocks and the entries of $x_F$ have the same algebraic
closure over $k$, since their classes span the same $\Q$-subspace of
$\Omega^\times/k^\times$. Applying the chain rule in decreasing order of depth,
\begin{equation}\label{eq:sum}
  \dim_\Q V_F-\rho_x(F)=\sum_g(m_g-q_g).
\end{equation}
Completing the rows of $\pi_g$ to an invertible rational matrix with
integral entries gives an isogeny of $r$-tori through which $\pi_g$
factors as a coordinate projection; so $\pi_g$ lowers the dimension of
$\sigma_gY$ by at most $r-m_g$. Since $\sigma_gz$ is generic on $\sigma_gY$
over $P_g$ and $\td{\sigma_gz}{P_g}=H$, \eqref{eq:block} and
$E_g\subseteq P_g$ give
\begin{equation}\label{eq:local}
  q_g\ \ge\ \td{b_g}{P_g}\ \ge\ H-(r-m_g),\qquad\text{so}\qquad
  0\le m_g-q_g\le r-H .
\end{equation}

\subsection{A drop at an exterior level}
The following lemma is the key point: a loss of dimension at any level is
detected by the shifted coefficient tuple $\sigma_gc$.

\begin{lemma}[Drop lemma]\label{lem:drop}
If $q_g<m_g$, then $\td{b_g}{E_g(\sigma_gc)}\le q_g-1$.
\end{lemma}

\begin{proof}
Let $B_g=\loc(b_g/E_g)$. It is a proper irreducible subvariety of
$\G^{m_g}$, absolutely irreducible because $E_g$ is algebraically closed.
The point $\sigma_gz$ is generic on $\sigma_gY=\loc(\sigma_gz/P_g)$ over $P_g$.
The defining equations of $B_g$ have coefficients in $E_g\subseteq P_g$ and
vanish at $b_g=u_g\pi_g(\sigma_gz)$ with $u_g$ over $P_g$, so they vanish on
$u_g\pi_g(\sigma_gY)$. Since $\sigma_gD=(\sigma_gz)^{-1}\sigma_gY$, this says
\begin{equation}\label{eq:contain}
  b_g\cdot\pi_g(\sigma_gD)\subseteq B_g .
\end{equation}

Let $K_g=\acl(E_g(\sigma_gc))$ and suppose, for a contradiction, that
$\td{b_g}{K_g}=q_g$. Then $b_g$ is generic over $K_g$ on the absolutely
irreducible variety $B_g$. Choose a nonzero Laurent polynomial
$A(X)=\sum_{\gamma\in I}a_\gamma X^\gamma$ over $E_g$ vanishing on $B_g$ with
$|I|$ minimal. Then $|I|\ge2$, because $B_g\subseteq\G^{m_g}$ is nonempty;
fix distinct $\alpha,\beta\in I$. By minimality, the monomials $X^\gamma$,
$\gamma\in I'$, are linearly independent over $E_g$ in the coordinate ring
of $B_g$ for every proper subset $I'\subsetneq I$. They remain independent
over $K_g$ in the coordinate ring $K_g\otimes_{E_g}E_g[B_g]$ of $B_g$ over $K_g$,
since linear independence is preserved by extension of scalars.

The variety $\sigma_gD$ is defined over $K_g$ and is free. The character
$(\beta-\alpha)\circ\pi_g$ of $\G^r$ is nontrivial because $\pi_g$ has full
row rank, so it is not identically $1$ on $\sigma_gD$. As $K_g$ is
algebraically closed, the $K_g$-points are dense in $\sigma_gD$, so there is
$v\in(\sigma_gD)(K_g)$ such that $w=\pi_g(v)$ satisfies $w^{\beta-\alpha}\ne1$.
By \eqref{eq:contain}, $A(wb_g)=0$, and of course $A(b_g)=0$. Hence the
Laurent polynomial
\[
  A(wX)-w^\alpha A(X)=\sum_{\gamma\in I}a_\gamma(w^\gamma-w^\alpha)X^\gamma
\]
over $K_g$ vanishes at $b_g$. Its coefficient at $X^\alpha$ is zero and its
coefficient at $X^\beta$ is not. Since $b_g$ is generic on $B_g$ over $K_g$,
it vanishes on $B_g$, which contradicts the independence of the monomials
$X^\gamma$, $\gamma\in I\setminus\{\alpha\}$, over $K_g$.
\end{proof}

\subsection{Summing the losses}
\begin{proof}[Proof of \cref{thm:ultra}]
Fix $F$ and let $T$ be the set of occurring depths $g\notin F$ with
$q_g<m_g$. Then $T$ is finite and disjoint from $F$. Adjoin the single tuple
$c_T=(\sigma_gc)_{g\in T}$ to the base of the chain rule used for
\eqref{eq:sum}. The blocks of later depth that define $E_g$ do not change,
so
\begin{equation}\label{eq:charge}
  \infom{x_F}{c_T}=\sum_g\bigl(q_g-\td{b_g}{E_g(c_T)}\bigr)\ \ge\ |T| .
\end{equation}
Every summand is nonnegative, and for $g\in T$ it is at least $1$ by
\cref{lem:drop}, since $E_g(c_T)\supseteq E_g(\sigma_gc)$. Because we
condition on one tuple throughout the chain, no dependence is counted twice.

Choose witnesses $A_J$ and $A_x$ for $h(J)$ and $h(x)$. By monotonicity of
mutual information and \cref{lem:boundary},
\[
  |T|\ \le\ \infom{x_F}{c_T}\ \le\ \infom{J_F}{J_T}\ \le\ \rho(J)\,\partial_{A_J}(F).
\]
Now combine \cref{lem:pivot}, \eqref{eq:sum} and \eqref{eq:local}. Among the
occurring depths, at most $|F|$ lie in $F$, each contributing at most $r-H$;
the others contribute only if they lie in $T$, each at most $r$. Hence
\[
  (n-\ell)|F|-\rho_x(F)\ \le\ \sum_g(m_g-q_g)\ \le\ (r-H)|F|+r\,\rho(J)\,\partial_{A_J}(F).
\]
Let $F$ run through boxes in a finitely generated subgroup of $\Gamma$
containing $A_J\cup A_x$ and a nonzero element (or $F=\{0\}$ if $\Gamma=0$).
By \cref{rem:boundary-uniform}, $\partial_{A_J}(F)/|F|\to0$ and
$\rho_x(F)/|F|\to h(x)$. Hence $h(x)\ge n-\ell-r+H$, and
\cref{prop:diff} gives
\[
  h(x)\ \ge\ n-\ell-r+H\ \ge\ d+n-R-\ell .\qedhere
\]
\end{proof}

\subsection{An exterior level created by cancellation}
The following example shows that exterior levels do occur, and how
\cref{lem:drop} detects them.

\begin{example}\label{ex:cancellation}
Let $t_i$ be transcendental over $k_i$, $q_i=p^i$, and
$x_i=(t_i,\ t_i^{1+q_i},\ t_i(1-t_i)^{q_i})$. Write $t=[t_i]$, $a=[i]\in\sN$,
$g=a+\Z>0$ and $s=\sigma_at$. Then $L_i=k_i(t_i)$ and $x=(t,ts,t(1-s))$.
Each entry of $x$ has depth $0$, since its order at $t_i=0$ is prime to $p$.
Dividing the last two entries by the first, however, produces the block
$(s,1-s)$ of depth $g$. Its two classes are independent at that depth: shifting
back gives $t$ and $1-t$, which are multiplicatively independent modulo
$\Pbar^\times$, because $t\in L\setminus L^p$ is transcendental over $P$ by
$L\cap\Pbar=P$.

For $F=\{0\}$ we may take the blocks $b_0=t$ and $b_g=(s,1-s)$, so
$g\notin F$ and $m_g-q_g=2-1=1$. Here $z=(t,1-t)$ is a basis of $G_0$, the
variety $D$ is $\{tX_1+(1-t)X_2=1\}$, and with $a(g)=a$ the shifted
coefficient tuple is $\sigma_gc=(s,1-s)$, which determines $b_g$ completely.
So the exterior loss is detected by exactly one unit in \eqref{eq:charge}.
\end{example}
\section{Arithmetic translates}\label{sec:arith}

Even for torsion $c$, a character constant on an atypical component
$S\subseteq X\cap cT$ need not take a torsion value there. We therefore apply
\cref{thm:geo} over $C_0=\overline{\Fp}$ to an enlarged variety, whose extra
coordinates encode the coefficients of $X$. To avoid creating unwanted
multiplicative relations, we split each coefficient as a sum of two
independent variables.

\begin{proof}[Proof of \cref{thm:arith}]
Fix a list $a=(a_1,\dots,a_b)$ of the nonzero coefficients of a set of
defining equations of $X$, and put $D_X=\dim X$. Let $S\subseteq X$ be
irreducible with $e_g>0$, let $x$ be generic on $S$ over $K$, choose
$u_1,\dots,u_b$ algebraically independent over $K(x)$, and put
$v_j=a_j-u_j$. All $u_j,v_j$ are nonzero. Let
\[
  B=\loc\bigl((g,u,v)/C_0\bigr),\qquad W=\loc\bigl((x,g,u,v)/C_0\bigr).
\]
The variety $B$ does not depend on $S$. Since $C_0(g,u,v)\subseteq K(u)$ and
$\td{x}{K(u)}=\dim S$,
\begin{equation}\label{eq:ar-dim}
  \dim W\ \ge\ \dim B+\dim S .
\end{equation}
Over $B$ impose the equations of $X$ with each $a_j$ replaced by $u_j+v_j$,
and let $Z$ be the union of the irreducible components of the resulting
closed set that dominate $B$. After extension of the base field, the fibre
over the generic point $(g,u,v)$ of $B$ is $X$ with its original
coefficients, so $\dim Z=\dim B+D_X$ by the fibre dimension theorem. The
irreducible variety $W$ lies in this closed set and dominates $B$, so
$W\subseteq Z$. Both $Z$ and its ambient torus $\G^{n+s+2b}$ are independent
of $S$.

If $x^{m'}\in\Delta_g$ on $S$, then $x^{Nm'}g^{\beta}\in C_0^\times$ for some
$N\ge1$ and $\beta\in\Z^s$, and $(Nm',\beta,0,0)\in\Lambda(W)$. Independent
vectors $m'$ give independent vectors of $\Lambda(W)$, so $t(W)\ge t_g(S)$ and,
by \eqref{eq:ar-dim},
\[
  e(W,Z)\ \ge\ \dim S+t_g(S)-D_X=e_g>0 .
\]
\Cref{thm:geo} over $C_0$, applied to $W\subseteq Z$, gives $e(W,Z)\ge e_g$
independent vectors of complexity at most $B_0$, where $B_0$ depends only
on $Z$, with
\begin{equation}\label{eq:ar-eq}
  x^mg^\beta u^\alpha v^\gamma=\zeta,\qquad\zeta\in C_0^\times .
\end{equation}
In the rational function field $K(x)(u)$, consider the orders along the
distinct divisors $u_j=0$ and $u_j=a_j$; they are distinct because
$a_j\ne0$. All of $x$, $g$, $\zeta$ and the other $u_{j'},v_{j'}$ are units
along these divisors, so \eqref{eq:ar-eq} forces $\alpha_j=\gamma_j=0$. If
moreover $m=0$, then $g^\beta\in C_0^\times$ and $\beta=0$ by the independence of
$g$ modulo $C_0^\times$. As the same holds for every integral combination of
the vectors, their projections $m$ to the $x$-coordinates are independent.

For the given $S$, the finitely many constants $\zeta$ lie in one finite
field $\mathbb F_{p^f}$. Multiplying each vector by $p^f-1$ removes the
constants, preserves independence, and at most doubles the complexity in
\eqref{eq:sparse}, whatever $f$ is (\cref{sec:lean}, \texttt{sparse\_sub\_one\_mul}).
So $B=2B_0$ works. The equations hold at the generic point $x$ of $S$ over
$K$, hence on $S$.

Finally, if $c\in\Delta_g^n$ and $S$ is a component of $X\cap cT$, every
character trivial on $T$ takes values in $\Delta_g$ on $S$, so
$t_g(S)\ge n-\dim T$ and $e_g\ge\epsilon(S,X,T)$. For torsion $c$ take $g$
empty.
\end{proof}

\begin{example}[The bound is not uniform in families]\label{ex:nonuniform}
Let $K$ have positive transcendence degree over $C_0$, fix $z\in K$
transcendental over $C_0$, and for $N\ge1$ let
\[
  X_N=\{(z,z^N)\}\subseteq\G^2,\qquad T_N=\{(t,t^N):t\in\G\}.
\]
The component $X_N$ of $X_N\cap T_N$ has excess $0-(0+1-2)=1$, and the
translating point is the identity. A character $m\in\Z^2$ with $x^m=1$ on
$X_N$ must be $m=(-Nb,b)$ with $b\ne0$. We claim that for every $B$ there is
$N$ such that no such vector has complexity at most $B$; so the bound in
\cref{thm:arith} depends on $X$ and not only on its format.

Suppose $(-Nb,b)$ has complexity at most $B$, write $j=v_p(b)$ and divide
by $p^j$. The terms of \eqref{eq:sparse} with $a_\nu<j$ add up to a vector
divisible by $p^j$, because the row and the other terms are; divided by $p^j$
it has norm at most $B^2$. The remaining terms have exponents $a_\nu-j\ge0$.
Modulo $p^h$ the terms with $a_\nu-j\ge h$ vanish, so the normalised row
$(-Nb',b')$, $b'=b/p^j$, takes at most $O_B((h+1)^B)$ values modulo $p^h$. As
$b'$ is a unit modulo $p$, each value determines $N$ modulo $p^h$. For large
$h$ the $p^h$ residues of $N$ outnumber these values. This argument is
formalised in full (\cref{sec:lean}, \texttt{nonuniform}).
\end{example}

\appendix

\section{A computable bound by proof search}\label{sec:algo}

The proof of \cref{thm:ultra} can be turned into an algorithm computing a
bound for the \emph{first} assertion of \cref{thm:geo}, that is, for $e$
independent vectors. We encode the properties of the ultraproduct used in
the proof in a recursively enumerable first order theory; a finite
refutation then bounds the complexity of the expressions needed in actual
function fields. This gives no estimate of the size of the bound. We do not
claim an algorithm for the bound $e+1$ in the equality case.

\begin{proposition}\label{prop:recursive}
There is an algorithm which, given $p$, $n$ and bounds on the number and
total degrees of the equations of $X\subseteq\G^n$, returns $B$ such that
$\Lambda(S)$ contains $e(S,X)$ independent vectors of complexity at most $B$
for every irreducible closed $S\subseteq X$ with $e(S,X)>0$.
\end{proposition}

\begin{proof}
Fix a triple $(d,R,D)$ with $0\le d\le R\le n$, $d\le D\le n$ and
$q=d+n-R-D>0$. Consider the universal family of the given format, padding
lists with zero equations. A formula in the parameters expressing that the
fibre has dimension at most $D$ can be computed: for each projection to
$D+1$ coordinates, eliminate the other variables in $\ACF_p$ and put the
result in disjunctive normal form. A conjunction of polynomial equations and
inequations defines a dense subset of the target torus exactly when all its
equations vanish identically and none of its inequations does, which is a
finite test on coefficients; a finite union is dense exactly when one of its
terms is. A variety of dimension greater than $D$ has a dense such
projection, obtained from a transcendence basis among the coordinates of a
generic point of a component.

We describe a recursively enumerable theory $\mathcal T_{d,R,D}$. It has a
sort for a discretely ordered commutative ring $I$ with least positive
element $1$, and sorts for fields $k\subseteq L\subseteq\Omega$ of
characteristic $p$ with $k$ and $\Omega$ algebraically closed. It has an
increasing function $E:I_{\ge0}\to I_{>0}$ with $E(0)=1$, $E(1)=p$ and
$E(a+b)=E(a)E(b)$, and an action $(a,f)\mapsto\sigma_af$ of the additive group
of $I$ on $\Omega$ by field automorphisms. The axioms are as follows.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Each $\sigma_a$ preserves $k$ setwise, $\sigma_1$ is the Frobenius map,
and $\sigma_aL\subseteq L$ for $a\ge0$. For every $f\in L\setminus k$ there is a
greatest $a\ge0$ with $f\in\sigma_aL$.
\item A distinguished tuple $x\in(L^\times)^n$ lies in a fibre, over
parameters from $k$, satisfying the dimension test above. Some $d$ entries of
$x$ form a $p$-basis of $L$, expressed by the finitely many spanning and
independence conditions on monomials.
\item For every standard list describing a tuple $y$ of length $N$, obtained
by adjoining to $x$ products of integral powers of signed shifts of $x$,
quantify universally over the shift indices in $I$. If $y\in(L^\times)^N$,
then for each standard $j\ge1$ there are $N-R$ vectors modulo $p^j$,
independent modulo $p$, whose monomials in $y$ lie in $L^{p^j}$. For each list
and $j$ this is a finite disjunction.
\item For every standard list of $q$ expressions with integer coefficient
vectors, quantify universally over nonnegative indices, and forbid that the
vectors $m_j=\sum_\nu E(a_{j\nu})v_{j\nu}\in I^n$ have a nonzero
$q\times q$ minor while each product $\prod_\nu(\sigma_{a_{j\nu}}x)^{v_{j\nu}}$
lies in $k^\times$.
\end{enumerate}

An actual instance, coming from a generic point $x$ of some $S$, is obtained
with $I=\Z$, $E(a)=p^a$, $L=k(x)$ and $\Omega=\overline L$. It satisfies
(i)--(iii): for (i) use divisors, and for (iii) clear inverse shifts and take
a basis of the saturated lattice of exact relations. It satisfies every
finite part of (iv) for which it lacks $q$ independent vectors of the
specified forms.

We claim that $\mathcal T_{d,R,D}$ has no model. In a model, let
$\Gamma=I/\Z$, ordered by convexity of the standard integers, and define $P$
externally as the intersection of the standard Frobenius powers of $L$. Let
$\ell$ be the largest number of expressions as in (iv) with values in
$k^\times$ whose vectors are independent over $\Frac(I)$, and keep these
expressions together with their vectors. Axiom (iv) gives $\ell<q$. The proof
of \cref{thm:ultra} applies, with the following modifications.
\begin{itemize}
\item If $\Gamma=0$, then $I=\Z$; use $F=\{0\}$ in place of growing boxes
throughout, so that both boundaries vanish. Otherwise the box arguments
apply unchanged.
\item The proof of \cref{lem:pivot} only multiplies an expression by a
common forward shift and uses domination of lower terms. For a gap larger
than every standard integer, the value of $E$ exceeds every standard bound,
by monotonicity and $E(j)=p^j$ for standard $j$. So the separated expression
has a nonzero vector in $I^n$.
\item Axiom (i) defines $o(f)$. At the maximal index $a$,
$\sigma_{-a}f\in L\setminus L^p$, and raising it to a standard exponent prime to
$p$ preserves this; this proves \eqref{eq:order}. Axiom (ii) provides the
$p$-basis used in \cref{prop:diff}.
\item For the tuple $y=(x,z)$, axiom (iii) provides the summand of Step~1 of
\cref{prop:diff}. For each $j$ the admissible ordered systems of vectors
modulo $p^j$ form a nonempty finite set, and reduction maps admissible
systems to admissible systems. By K\"onig's lemma the resulting finitely
branching tree has an infinite branch. Its vectors are independent modulo
$p$, so they span a direct summand of $\Z_p^N$ and satisfy
\eqref{eq:compatible}. The rest of the differential argument does not use
factor fields.
\end{itemize}
If $r=0$, then $V_\infty=0$ and $x\in(k^\times)^n$, and the first $q$ unit
vectors contradict (iv). If $r>0$, the arguments of
\cref{sec:boundary,sec:depth,sec:diff,sec:comparison} give
$D\ge\rho(x)\ge h(x)\ge d+n-R-\ell>D$, a contradiction.

By the completeness theorem, enumerating proofs from $\mathcal T_{d,R,D}$
eventually finds a refutation. Let $B_{d,R,D}$ be the maximum of $1$, the
numbers of terms, and the absolute values of the coefficients in the finitely
many instances of (iv) used in it. A counterexample at this bound would be a
model of the axioms used, which is impossible. The maximum of $B_{d,R,D}$ over
the finitely many triples, with $1$ for an empty list, is the required bound.
\end{proof}

\section{Formal verification in Lean}\label{sec:lean}

A part of the argument has been formalised in Lean~4 \cite{Lean4} (version
4.33.0) using Mathlib \cite{Mathlib20} (release \texttt{v4.33.0}). The
formalisation consists of about 2400 lines in eleven files. It builds without
errors, contains no \texttt{sorry}, no new axioms and no
\texttt{native\_decide}, and the command \texttt{\#print axioms} reports only
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound} for all
main statements. The statements are abstract versions of the lemmas: for
instance, the boundary estimate is proved for any invariant polymatroid on an
abelian group, and the drop lemma for any algebraically closed field. We
emphasise that \emph{\cref{thm:geo,thm:arith,thm:ultra} are not formalised
end to end}. The correspondence is as follows.

\smallskip
\noindent\textbf{Fully formalised.}
\begin{itemize}
\item F\o lner sets: every abelian group has almost invariant finite
subsets (\texttt{exists\_\allowbreak almost\_\allowbreak invariant}).
\item \Cref{lem:boundary}, both \eqref{eq:volume} (\texttt{rk\_le}) and
\eqref{eq:boundary} (\texttt{IsWitness.info\_le}), for invariant polymatroids,
together with the existence of witnesses and sets of small boundary.
\item Field automorphisms acting on an algebraically closed field give such
a polymatroid for transcendence degree (\texttt{fieldShiftSystem}).
\item The summation step of \cref{sec:comparison}: given level data as in
\eqref{eq:sum}, \eqref{eq:local} and \cref{lem:drop}, the number of exterior
levels is bounded by the boundary (\texttt{card\_exterior\_le}) and the final
inequality follows (\texttt{comparison}).
\item \Cref{lem:drop} (\texttt{exterior\_drop}). Its hypotheses are an
abstract form of \eqref{eq:contain} (multiplication by a family of points
preserves polynomial relations over $E_g$), that these points are algebraic
over $E_g(\sigma_gc)$, and that they separate monomials, which is what
freeness of $\sigma_gD$ provides.
\item The independence of translates and the bound $r\le n$ of
\cref{lem:finite}, in an abstract $\Q$-vector space form
(\texttt{graded\_dim\_le}).
\item The identity \eqref{eq:dlog} for any derivation with $D^p=0$
(\texttt{iterate\_logDeriv}) and the descent part of \cref{lem:log}
(\texttt{linearIndependent\_logDeriv}).
\item The last step of \cref{prop:diff}: a decreasing sequence of nonzero
subspaces spanned over decreasing subfields contains a common nonzero vector
with entries in the intersection of the subfields (\texttt{exists\_common\_vector}).
\item The domination argument of \cref{lem:pivot}
(\texttt{separated\_sum\_ne\_zero}), the doubling of complexity used in
\cref{sec:arith} (\texttt{sparse\_sub\_one\_mul}), and \cref{ex:nonuniform} in
full (\texttt{nonuniform}).
\end{itemize}

\noindent\textbf{Formalised conditionally.} The statement
\texttt{main\_inequality} derives \eqref{eq:main} from the pivot bound of
\cref{lem:pivot}, the differential estimate \eqref{eq:diff} and the level
data of \cref{sec:comparison}, all taken as hypotheses.

\smallskip
\noindent\textbf{Not formalised.} The ultraproduct construction and the
verification that it satisfies these hypotheses; the depth function and
\cref{lem:graded}; \cref{prop:diff} as a whole (Kähler differentials, $p$-bases,
$p$-adic relation lattices and the divisor argument); the deduction of
\cref{thm:geo} from \cref{thm:ultra}, including the equality case; the
construction in the proof of \cref{thm:arith}; and \cref{sec:algo}.
The source files and build instructions accompany this manuscript.

\end{document}